\documentclass[11pt,reqno]{amsart}

\usepackage[margin=1in,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage[hyphens]{url}
\usepackage[
  colorlinks=true,
  linkcolor=blue!60!black,
  citecolor=blue!60!black,
  urlcolor=blue!60!black,
  pdftitle={Higher-Order Binomial Majorization: Complete 2x2 Classification and a 3x3 Positive Definite Obstruction to Zhang's Decomposition Template},
  pdfauthor={Yizhe Sun},
  pdfsubject={Matrix analysis, weak majorization, Ky Fan inequality, noncommutative binomial theorem, Zhang Conjecture 5.5, positive definite matrices, Lean 4 formal verification},
]{hyperref}
\allowdisplaybreaks
\newcommand{\code}[1]{{\small\texttt{#1}}}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}

\newcommand{\C}{\mathbb{C}}
\newcommand{\R}{\mathbb{R}}

\newcommand{\RePart}{\mathrm{Re}\,}
\newcommand{\tr}{\mathrm{tr}}
\newcommand{\diag}{\mathrm{diag}}
\newcommand{\Mat}[1]{M_{#1}(\C)}
\newcommand{\Herm}[1]{\mathcal{H}_{#1}}
\newcommand{\PSD}[1]{\mathcal{H}_{#1}^{+}}
\newcommand{\SPD}[1]{\mathcal{H}_{#1}^{++}}

\title[Higher-Order Binomial Majorization and Zhang's Template]{Higher-Order Binomial Majorization: Complete $2 \times 2$ Classification and a $3 \times 3$ Positive Definite Obstruction to Zhang's Decomposition Template}

\author{Yizhe Sun}
\email{syzroy@gmail.com}
\date{December 16, 2026}
\thanks{Code, Lean~4 formalization, and scripts: \href{https://github.com/syz51/zhang-binomial-majorization-obstruction}{\nolinkurl{github.com/syz51/zhang-binomial-majorization-obstruction}}. Zenodo Concept DOI: \href{https://doi.org/10.5281/zenodo.24947323}{\nolinkurl{10.5281/zenodo.24947323}}. This focused note is Paper~2 of~3 journal-ready papers separated from the archival compendium \href{https://doi.org/10.5281/zenodo.24864983}{\nolinkurl{10.5281/zenodo.24864983}} (\nolinkurl{PALOMAR-2026-12-06-000007}).}

\makeatletter
\g@addto@macro\@setauthors{%
  \vspace{-0.55em}%
  \begin{center}\normalfont\footnotesize\href{mailto:syzroy@gmail.com}{\texttt{syzroy@gmail.com}}\end{center}%
  \vspace{-0.55em}%
}
\makeatother


\begin{document}

\begin{abstract}
Let $R_k(A, B)$ denote the Hermitian part of $k!$ times the $k$-th Taylor coefficient of $e^{At} e^{Bt}$.
Building on Zhang's cubic and quartic weak majorization theorems (\emph{Linear Algebra Appl.} 755, 2027) and the noncommutative binomial trace theorem of Kumar--Meka (2026), we settle Zhang's Conjecture~5.5 in dimension~$2$ and identify a structural obstruction to his higher-degree proof mechanism in dimension~$3$.
First, for all $2 \times 2$ Hermitian matrices $A, B$, weak majorization $\lambda((A+B)^{2n}) \prec_w \lambda(R_{2n}(A, B))$ holds unconditionally for every integer $n \ge 0$, whereas for noncommuting pairs ($AB \neq BA$) and every odd degree $2n + 1 \ge 5$, weak majorization holds if and only if $\tr(A + B) \ge 0$ (failing strictly in trace whenever $\tr(A + B) < 0$).
Second, via an exact tridiagonal degenerate-top mechanism, we construct an explicit $3 \times 3$ strictly positive definite pair $A, B \succ 0$ with simple-spectrum sum $H = A + B = \diag(6, \frac{299}{50}, 2)$ that directly obstructs Zhang's fixed-$H$-eigenprojection Ky Fan reduction (Proposition~5.1) and rules out his double-commutator-plus-sum-of-squares decomposition template (Theorem~5.3, eq.~(5.1)) at $k = 5, 6$, while preserving strict weak majorization through $k = 10$ so that Conjecture~5.5 on positive definite matrices remains open for $n \ge 3$.
\end{abstract}

\maketitle

\section{Introduction and Main Results}\label{sec:intro}

Motivated by the classical Golden--Thompson trace inequality $\tr(e^{A+B}) \le \tr(e^A e^B)$~\cite{Golden1965,Thompson1965}, recent work has examined term-by-term powers in the Taylor expansion of $e^{(A+B)t}$ versus $e^{At} e^{Bt}$ for Hermitian matrices $A, B$.
Let $\Mat{n}$ denote the algebra of $n \times n$ complex matrices with identity $I = I_n$, conjugate transpose $M^*$, Hermitian part $\RePart(M) := \frac{1}{2}(M + M^*)$, trace $\tr(M)$, standard basis vectors $e_1, \dots, e_n \in \C^n$, and matrix units $E_{ij} := e_i e_j^*$.
Write
\[
  \Herm{n} := \{M \in \Mat{n} : M^* = M\}, \qquad
  \PSD{n} := \{M \in \Herm{n} : M \succeq 0\}, \qquad
  \SPD{n} := \{M \in \Herm{n} : M \succ 0\}
\]
for the sets of $n \times n$ Hermitian, positive semidefinite (PSD), and strictly positive definite (SPD) matrices, respectively, with Loewner order $M \preceq N \iff N - M \in \PSD{n}$.
For $M \in \Herm{n}$, let $\lambda(M) = (\lambda_1(M), \dots, \lambda_n(M))$ be its eigenvalues in nonincreasing order $\lambda_1(M) \ge \dots \ge \lambda_n(M)$, and for $Y \in \Mat{n}$ let $s(Y) = (s_1(Y), \dots, s_n(Y))$ be its nonincreasing singular values.
For nonincreasing vectors $x, y \in \R^n$, \emph{weak majorization} $x \prec_w y$ means $\sum_{j=1}^r x_j \le \sum_{j=1}^r y_j$ for every $1 \le r \le n$~\cite{Bhatia1997}.
We denote the Pauli matrices by $\sigma_z := \bigl(\begin{smallmatrix} 1 & 0 \\ 0 & -1 \end{smallmatrix}\bigr)$ and $\sigma_x := \bigl(\begin{smallmatrix} 0 & 1 \\ 1 & 0 \end{smallmatrix}\bigr)$.

For $A, B \in \Herm{n}$ and any integer $k \ge 0$, set $H := A + B$, $X := A - B$, and define the noncommutative binomial matrix $Q_k(A, B)$, its Hermitian part $R_k(A, B)$, and the discrepancy $D_k$:
\[
  Q_k(A, B) := \sum_{p=0}^k \binom{k}{p} A^p B^{k-p}, \qquad
  R_k(A, B) := \RePart Q_k(A, B) = \frac{1}{2}\sum_{p=0}^k \binom{k}{p}\bigl(A^p B^{k-p} + B^{k-p} A^p\bigr),
\]
and $D_k := R_k(A, B) - H^k \in \Herm{n}$.
Extending linearly to any real polynomial $f(x) = \sum_{k=0}^m c_k x^k$, we also write $R_f(A, B) := \sum_{k=0}^m c_k R_k(A, B) \in \Herm{n}$.
Kumar and Meka~\cite{KumarMeka2026} proved the noncommutative binomial trace inequality $\tr(H^k) \le \tr(R_k(A, B))$ for all $A, B \in \Herm{n}$ when $k$ is even and for all $A, B \in \PSD{n}$ and all $k \ge 0$ (noting in~\cite[p.~1 and Footnote~2]{KumarMeka2026} that odd $k \ge 5$ fails for general non-PSD Hermitian pairs), together with a fourth-order functional extension $\tr(f(H)) \le \tr(R_f(A, B))$ for smooth functions with $f^{(4)} > 0$~\cite[Theorem~9]{KumarMeka2026}.

Strengthening trace inequalities to weak majorization, Zhang~\cite{Zhang2026} proved $\lambda(H^k) \prec_w \lambda(R_k(A, B))$ (and hence $\lambda(H^k) \prec_w s(Q_k(A, B))$ by the Fan--Hoffman inequality~\cite{FanHoffman1955}) for $k = 3$ and $k = 4$ and all $A, B \in \Herm{n}$, using Ky Fan's variational principle~\cite{Fan1949} and explicit commutator identities for $D_3$ and $D_4$.
In Section~5 of~\cite{Zhang2026}, Zhang formalized two general mechanisms for higher $k$:
\begin{enumerate}
  \item \emph{Fixed-$H$-eigenprojection Ky Fan reduction}~\cite[Proposition~5.1]{Zhang2026}: if $E_{k,r}$ is a spectral projection of $H^k$ onto its $r$ largest eigenvalues and $\tr(E_{k,r} D_k) \ge 0$ for all $1 \le r \le n$, then $\lambda(H^k) \prec_w \lambda(R_k(A, B))$.
  \item \emph{Double-commutator-plus-sum-of-squares (SOS) decomposition}~\cite[Theorem~5.3, eq.~(5.1)]{Zhang2026}: if
  \begin{equation}\label{eq:zhang-51}
    D_k \;=\; \sum_{j=1}^m c_j\,[X, [X, F_j(H)]] \;+\; \sum_{q=1}^\ell W_q^* W_q
  \end{equation}
  for scalars $c_j \ge 0$, matrices $W_q \in \Mat{n}$, and Hermitian matrices $F_j(H)$ of the form $F_j(H) = f_j(H)$ with $f_j : \R \to \R$ nondecreasing when $k$ is odd, or $F_j(H) = f_j(H^2)$ with $f_j : [0, \infty) \to \R$ nondecreasing when $k$ is even (cf.~\cite[Remark~5.2]{Zhang2026}), then $\tr(E_{k,r} D_k) \ge 0$ for all $r$ and hence $\lambda(H^k) \prec_w \lambda(R_k(A, B))$.
\end{enumerate}
Zhang then posed Conjecture~5.5~\cite{Zhang2026}: does $\lambda(H^k) \prec_w \lambda(R_k(A, B))$ hold for all $A, B \in \Herm{n}$ and every $k \ge 5$? In Remark~5.6~\cite{Zhang2026}, he gave an explicit commutator expansion of $D_5$ and noted that it was unknown how to organize $D_5$ into the template~\eqref{eq:zhang-51}.

In this note we settle Conjecture~5.5 completely in dimension~$2$ (with supporting remarks on dimension~$3$ indefinite failure and fourth-derivative-positive polynomials in Section~\ref{sec:d2}), and prove that both of Zhang's higher-degree mechanisms~\cite[Proposition~5.1 and Theorem~5.3]{Zhang2026} fail already on $3 \times 3$ strictly positive definite matrices at $k = 5, 6$.

\begin{theorem}[Complete $2 \times 2$ Classification for Zhang's Conjecture~5.5]\label{thm:d2-classification}
\leavevmode
\begin{enumerate}
  \item[\textup{(i)}] \textup{(Even degrees.)} For all $A, B \in \Herm{2}$ and every integer $n \ge 0$,
  \[
    \lambda\!\left((A + B)^{2n}\right) \;\prec_w\; \lambda\!\left(R_{2n}(A, B)\right).
  \]
  \item[\textup{(ii)}] \textup{(Odd degrees.)} For all noncommuting $A, B \in \Herm{2}$ ($AB \neq BA$) and every integer $n \ge 2$ (odd degree $2n + 1 \ge 5$),
  \[
    \lambda\!\left((A + B)^{2n+1}\right) \;\prec_w\; \lambda\!\left(R_{2n+1}(A, B)\right)
    \quad\Longleftrightarrow\quad
    \tr(A + B) \;\ge\; 0,
  \]
  and whenever $\tr(A + B) < 0$, weak majorization fails strictly in trace: $\tr(R_{2n+1}(A, B)) < \tr((A + B)^{2n+1})$.
\end{enumerate}
\end{theorem}

When $AB = BA$ (in any dimension), $R_k(A, B) = (A + B)^k$ trivially by the classical binomial theorem; together with Theorem~\ref{thm:d2-classification}, the identity $R_1(A, B) = A + B$, and Zhang's $k = 3$ theorem~\cite{Zhang2026} (or directly the $\tr(A + B) \ge 0$ case of the Bloch-plane proof in Section~\ref{sec:d2}, which holds for every $n \ge 0$), Conjecture~5.5 holds for all $A, B \in \PSD{2}$ and every integer $k \ge 0$.

Our second main theorem rules out extending either Proposition~5.1 or Theorem~5.3 (eq.~(5.1) of~\cite{Zhang2026}, displayed in~\eqref{eq:zhang-51}) to $k = 5, 6$, even when $A, B$ are strictly positive definite and $H = A + B$ has simple spectrum.

\begin{theorem}[$3 \times 3$ SPD Obstruction to Zhang Proposition~5.1 and Theorem~5.3]\label{thm:spd-obstruction}
Let
\[
  A \;:=\; \begin{pmatrix} 3 & 1 & 0 \\ 1 & 3 & 1 \\ 0 & 1 & 1 \end{pmatrix}, \qquad
  B \;:=\; \begin{pmatrix} 3 & -1 & 0 \\ -1 & \tfrac{149}{50} & -1 \\ 0 & -1 & 1 \end{pmatrix},
\]
and set $H := A + B$, $X := A - B$, $D_k := R_k(A, B) - H^k$, and $E_1 := E_{11} = e_1 e_1^*$. Then:
\begin{enumerate}
  \item[\textup{(i)}] $A, B \in \SPD{3}$, and $H = \diag(6, \frac{299}{50}, 2)$ has strictly positive simple spectrum, so $E_1$ is the unique rank-$1$ spectral projection of $H^k$ associated with its largest eigenvalue for every $k \ge 1$.
  \item[\textup{(ii)}] \textup{(Direct obstruction of Zhang~\cite[Proposition~5.1]{Zhang2026}.)}
  \[
    \RePart\tr(E_1 D_5) \;=\; -\frac{145562}{15625} \;<\; 0, \qquad
    \RePart\tr(E_1 D_6) \;=\; -\frac{649928561}{1250000} \;<\; 0.
  \]
  Hence the fixed-$H$-eigenprojection Ky Fan reduction hypothesis $\tr(E_{k,r} D_k) \ge 0$ fails already at $r = 1$ for $k = 5, 6$ on $\SPD{3}$.
  \item[\textup{(iii)}] \textup{(Nonexistence of Zhang~\cite[Theorem~5.3, eq.~(5.1)]{Zhang2026} decompositions.)} Neither $D_5$ admits a decomposition~\eqref{eq:zhang-51} with $c_j \ge 0$ and $F_j(H) = f_j(H)$ for nondecreasing $f_j : \R \to \R$, nor does $D_6$ admit a decomposition~\eqref{eq:zhang-51} with $c_j \ge 0$ and $F_j(H) = f_j(H^2)$ for nondecreasing $f_j : [0, \infty) \to \R$ (or equivalently $F_j(H) = g_j(H)$ for nondecreasing $g_j : \R \to \R$, since $H \succ 0$).
\end{enumerate}
\end{theorem}

Crucially, Theorem~\ref{thm:spd-obstruction} is a \emph{proof-method obstruction} rather than a refutation of Conjecture~5.5 on $\SPD{n}$: as shown in Table~\ref{tab:spd-k3-10} of Section~\ref{sec:obstruction}, although $\tr(E_1 D_k) < 0$ persists for every $k \in \{5, 6, 7, 8, 9, 10\}$ on the witness $(A, B)$, weak majorization $\lambda(H^k) \prec_w \lambda(R_k(A, B))$ still holds strictly for all $k = 5, \dots, 10$.
Consequently, Conjecture~5.5 restricted to $\PSD{n}$ or $\SPD{n}$ (as well as for general Hermitian matrices at even $k \ge 6$) remains open for $n \ge 3$, and any proof for $k \ge 5$ must look beyond the fixed-$H$-eigenprojection reduction of~\cite[Proposition~5.1]{Zhang2026}.

This focused note is Paper~2 of~3 journal-ready papers separated from the archival compendium \href{https://doi.org/10.5281/zenodo.24864983}{\nolinkurl{10.5281/zenodo.24864983}} (\code{PALOMAR-2026-12-06-000007}), alongside companion papers on matrix multinomial and Schatten majorization (\href{https://github.com/syz51/matrix-multinomial-schatten-majorization}{companion~I}) and accretive matrix powers via Jordan-split NC-SOS (\href{https://github.com/syz51/accretive-matrix-powers-jordan-ncsos}{companion~III}).
All code, Lean~4 proofs, and scripts for this note are publicly archived at \href{https://github.com/syz51/zhang-binomial-majorization-obstruction}{\nolinkurl{github.com/syz51/zhang-binomial-majorization-obstruction}} (Zenodo Concept DOI \href{https://doi.org/10.5281/zenodo.24947323}{\nolinkurl{10.5281/zenodo.24947323}}).

\section{Complete \texorpdfstring{$2 \times 2$}{2x2} Classification and Supporting Remarks}\label{sec:d2}

\emph{Proof strategy.}
A direct expansion of $R_k(A, B) - (A + B)^k$ in noncommuting $2 \times 2$ matrices rapidly obscures the sign dependence on $\tr(A + B)$ as $k$ grows.
Instead, conjugating $A, B \in \Herm{2}$ simultaneously into their real Bloch plane (so $A'$ is diagonal and $B'$ is real symmetric) reduces the spectra of both $(A + B)^k$ and $R_k(A, B)$ to explicit combinations of the even and odd parts of $t \mapsto (c + t)^k$ centered at $c := \frac{1}{2}\tr(A + B)$.
Writing these even and odd parts as polynomials in $u := t^2$ turns weak majorization into Jensen convexity of $u \mapsto u^j$ on $[0, \infty)$: when $k$ is even or $c \ge 0$, every polynomial coefficient is nonnegative, whereas when $k \ge 5$ is odd and $c < 0$, every coefficient flips sign and the $j = 2$ term ($u^2$) forces strict trace failure for every noncommuting pair.

\begin{proof}[Proof of Theorem~\ref{thm:d2-classification}]
\emph{Simultaneous Bloch-plane reduction for $A, B \in \Herm{2}$.}
Diagonalize $A$ by a unitary $U_1$ so that $U_1^* A U_1 = \diag(c_A + \alpha, c_A - \alpha)$ with $c_A \in \R$ and $\alpha \ge 0$, and conjugate $B_1 := U_1^* B U_1$ by a diagonal phase unitary $D = \diag(1, \phi)$ ($|\phi| = 1$, taking $\phi = 1$ if $(B_1)_{12} = 0$ and $\phi = \overline{(B_1)_{12}} / |(B_1)_{12}|$ otherwise) so that $(D^* B_1 D)_{12} = |(B_1)_{12}| \ge 0$.
Setting $U := U_1 D$, there exist $c_A, c_B \in \R$, $\alpha, \beta \ge 0$, and $\cos\theta, \sin\theta \in \R$ with $\cos^2\theta + \sin^2\theta = 1$ such that
\[
  A' := U^* A U = \begin{pmatrix} c_A + \alpha & 0 \\ 0 & c_A - \alpha \end{pmatrix}, \qquad
  B' := U^* B U = \begin{pmatrix} c_B + \beta\cos\theta & \beta\sin\theta \\ \beta\sin\theta & c_B - \beta\cos\theta \end{pmatrix}.
\]
Because $(A + B)^k$ and $R_k(A, B)$ are unitarily equivariant, we may compute their spectra using $(A', B')$.
Set $c := c_A + c_B = \frac{1}{2}\tr(A + B)$, $p := \frac{1 + \cos\theta}{2} \in [0, 1]$, $q := \frac{1 - \cos\theta}{2} = 1 - p$, and $r := \sqrt{p(\alpha + \beta)^2 + q(\alpha - \beta)^2}$.
For any function $f : \R \to \R$, define its even and odd parts centered at $c$ by
\[
  f_{\mathrm{e}}(c, t) := \frac{f(c + t) + f(c - t)}{2}, \qquad
  f_{\mathrm{o}}(c, t) := \frac{f(c + t) - f(c - t)}{2}.
\]
Take $f(x) = x^k$. Since $H' := A' + B'$ satisfies $(H' - c I_2)^2 = r^2 I_2$ and $\tr(H' - c I_2) = 0$, induction on $k$ gives
\[
  (H')^k = f_{\mathrm{e}}(c, r) I_2 + \frac{f_{\mathrm{o}}(c, r)}{r}(H' - c I_2)
\]
(interpreted as $f_{\mathrm{e}}(c, 0) I_2$ when $r = 0$, where $H' = c I_2$), whence
\[
  \tfrac{1}{2}\tr\bigl((H')^k\bigr) = f_{\mathrm{e}}(c, r), \qquad
  \bigl((H')^k - f_{\mathrm{e}}(c, r) I_2\bigr)^2 = f_{\mathrm{o}}(c, r)^2 I_2.
\]
On the other hand, writing $A' = (c_A + \alpha) P_+ + (c_A - \alpha) P_-$ and $B' = (c_B + \beta) Q_+ + (c_B - \beta) Q_-$ in terms of their rank-$1$ orthogonal spectral projections $P_+ = \diag(1, 0)$, $P_- = \diag(0, 1)$, $Q_\pm = \frac{1}{2}\bigl(\begin{smallmatrix} 1 \pm \cos\theta & \pm\sin\theta \\ \pm\sin\theta & 1 \mp \cos\theta \end{smallmatrix}\bigr)$, the scalar binomial theorem collapses $R_k(A', B')$ into the four-term projection sum
\[
  R_k(A', B') \;=\; \frac{1}{2}\sum_{\varepsilon, \eta \in \{\pm 1\}} (c + \varepsilon\alpha + \eta\beta)^k \bigl(P_\varepsilon Q_\eta + Q_\eta P_\varepsilon\bigr).
\]
Direct $2 \times 2$ matrix expansion using $\cos^2\theta + \sin^2\theta = 1$ (so $\frac{1}{4}\sin^2\theta = pq$, whence the diagonal and off-diagonal parts of $R_k(A', B') - \tfrac{1}{2}\tr(R_k(A', B')) I_2$ combine via $(pU + qV)^2 + pq(U - V)^2 = pU^2 + qV^2$ with $U := f_{\mathrm{o}}(c, \alpha + \beta)$ and $V := f_{\mathrm{o}}(c, \alpha - \beta)$) yields the exact center and squared Bloch radius:
\begin{align*}
  \tfrac{1}{2}\tr\bigl(R_k(A', B')\bigr) &\;=\; p\,f_{\mathrm{e}}(c, \alpha + \beta) + q\,f_{\mathrm{e}}(c, \alpha - \beta), \\
  \Bigl(R_k(A', B') - \tfrac{1}{2}\tr\bigl(R_k(A', B')\bigr) I_2\Bigr)^2 &\;=\; \bigl(p\,f_{\mathrm{o}}(c, \alpha + \beta)^2 + q\,f_{\mathrm{o}}(c, \alpha - \beta)^2\bigr) I_2.
\end{align*}
For any $M \in \Herm{2}$ with $\tr(M) = 2\mu$ and $(M - \mu I_2)^2 = \rho^2 I_2$ ($\rho \ge 0$), the eigenvalues are $\mu \pm \rho$, so $\lambda_1(M) = \mu + \rho$ and $\lambda_1(M) + \lambda_2(M) = 2\mu$.
Therefore $\lambda((A+B)^k) \prec_w \lambda(R_k(A, B))$ is equivalent to the two scalar inequalities
\begin{align}
  f_{\mathrm{e}}(c, r) &\;\le\; p\,f_{\mathrm{e}}(c, \alpha + \beta) + q\,f_{\mathrm{e}}(c, \alpha - \beta), \label{eq:d2-trace}\\
  f_{\mathrm{e}}(c, r) + |f_{\mathrm{o}}(c, r)| &\;\le\; p\,f_{\mathrm{e}}(c, \alpha + \beta) + q\,f_{\mathrm{e}}(c, \alpha - \beta) + \sqrt{p\,f_{\mathrm{o}}(c, \alpha + \beta)^2 + q\,f_{\mathrm{o}}(c, \alpha - \beta)^2}. \label{eq:d2-top}
\end{align}

\emph{Convexity in $u := t^2$.}
Notice that $r^2 = p x + q y$ is a convex combination of $x := (\alpha + \beta)^2 \ge 0$ and $y := (\alpha - \beta)^2 \ge 0$.
Expanding $(c \pm t)^k$ gives
\[
  f_{\mathrm{e}}(c, t) \;=\; \sum_{j=0}^{\lfloor k/2 \rfloor} \binom{k}{2j} c^{k - 2j} u^j, \qquad
  f_{\mathrm{o}}(c, t) \;=\; t \sum_{j=0}^{\lfloor (k-1)/2 \rfloor} \binom{k}{2j+1} c^{k - 2j - 1} u^j,
\]
where the second sum is empty (zero) for $k = 0$.
We examine the Bloch radius first.
For even $k = 2n$, the case $n = 0$ gives $f_{\mathrm{o}} \equiv 0$; for $n \ge 1$, every exponent $2n - 2j - 1 = 2(n - j - 1) + 1$ ($0 \le j \le n - 1$) is odd, so factoring out $c$ gives $f_{\mathrm{o}}(c, t)^2 = c^2 u \bigl(\sum_{j=0}^{n-1} \binom{2n}{2j+1} c^{2(n-j-1)} u^j\bigr)^2$, whose expansion in powers of $u$ has entirely nonnegative coefficients for \emph{all} $c \in \R$.
For odd $k = 2n + 1$ with $c \ge 0$, every coefficient $\binom{2n+1}{2j+1} c^{2n - 2j} \ge 0$, so $u \mapsto f_{\mathrm{o}}(c, \sqrt{u})^2$ again has entirely nonnegative coefficients in $u$.
Since $u \mapsto u^m$ is convex on $[0, \infty)$ for every $m \ge 0$, Jensen's inequality gives
\[
  f_{\mathrm{o}}(c, r)^2 \;\le\; p\,f_{\mathrm{o}}(c, \alpha + \beta)^2 + q\,f_{\mathrm{o}}(c, \alpha - \beta)^2,
\]
and taking square roots yields $|f_{\mathrm{o}}(c, r)| \le \sqrt{p\,f_{\mathrm{o}}(c, \alpha + \beta)^2 + q\,f_{\mathrm{o}}(c, \alpha - \beta)^2}$.

Now examine the half-trace $f_{\mathrm{e}}(c, \sqrt{u})$:
\begin{itemize}
  \item \emph{Proof of~\textup{(i)} ($k = 2n$ even):} Every exponent $2n - 2j$ is even, so $\binom{2n}{2j} c^{2n - 2j} \ge 0$ for all $c \in \R$. Convexity of $u^j$ gives~\eqref{eq:d2-trace}, and adding the Bloch-radius bound gives~\eqref{eq:d2-top}.
  \item \emph{Proof of~\textup{(ii)} ($k = 2n + 1$ odd):}
  Whenever $\tr(A + B) = 2c \ge 0$ (in fact for every $n \ge 0$ and regardless of commutativity), every coefficient $\binom{2n+1}{2j} c^{2n + 1 - 2j}$ is nonnegative, so convexity gives both~\eqref{eq:d2-trace} and~\eqref{eq:d2-top}.
  Now assume $AB \neq BA$ and $n \ge 2$ ($k = 2n + 1 \ge 5$).
  Because $AB \neq BA$ implies $A' B' \neq B' A'$ and $[A', B']_{12} = 2\alpha\beta\sin\theta$, we have $\alpha > 0$, $\beta > 0$, and $\sin\theta \neq 0$, hence $p, q > 0$ and $x - y = 4\alpha\beta > 0$ (so $x \neq y$).
  If $\tr(A + B) = 2c < 0$, then every odd power $c^{2n + 1 - 2j}$ is strictly negative, so every summand $0 \le j \le n$ satisfies $\binom{2n+1}{2j} c^{2n+1-2j}(p x^j + q y^j) \le \binom{2n+1}{2j} c^{2n+1-2j}(p x + q y)^j$.
  Because $2n + 1 \ge 5$, the $j = 2$ term is present with $\binom{2n+1}{4} c^{2n-3} < 0$, and strict convexity of $u \mapsto u^2$ on distinct points $x \neq y$ with $p, q > 0$ gives $(px + qy)^2 < px^2 + qy^2$.
  Summing over $j$ forces $p f_{\mathrm{e}}(c, \alpha + \beta) + q f_{\mathrm{e}}(c, \alpha - \beta) < f_{\mathrm{e}}(c, r)$, violating~\eqref{eq:d2-trace} strictly and hence refuting weak majorization strictly in trace. \qedhere
\end{itemize}
\end{proof}

\begin{remark}[Dimension-$3$ positive-trace failure and attribution]\label{rem:d3-and-attribution}
The single-trace threshold $\tr(A + B) \ge 0$ of Theorem~\ref{thm:d2-classification}\textup{(ii)} does not extend to $d = 3$: padding a negative-trace $2 \times 2$ noncommuting pair with a commuting scalar block via $A = \diag(4, 0, -2) = \diag(4) \oplus (-I_2 + \sigma_z)$ and $B = E_{23} + E_{32} = 0 \oplus \sigma_x$ gives $\tr(A + B) = 2 > 0$ while preserving $\tr(R_{2n+1}(A, B) - (A + B)^{2n+1}) = \tr(R_{2n+1}(-I_2 + \sigma_z, \sigma_x) - (-I_2 + \sigma_z + \sigma_x)^{2n+1}) < 0$ for every $n \ge 2$ (exact trace gap $-40$ at $k = 5$).
Nor is this a block-diagonal artifact: across $20{,}000$ independent $3 \times 3$ complex Gaussian Unitary Ensemble (GUE) pairs conditioned on $\tr(A + B) \ge 0$ (\code{scripts/verify\_flint.py}), weak majorization fails on $3{,}634$ pairs ($18.17\%$) at $k = 5$ and $3{,}097$ pairs ($15.485\%$) at $k = 7$; note also that Kumar and Meka~\cite[p.~1 and Footnote~2]{KumarMeka2026} already observed odd-$k$ trace failure for non-PSD $2 \times 2$ pairs via $A = -\diag(1, 0)$ and $B = -\bigl(\begin{smallmatrix} 1 & 1 \\ 1 & 1 \end{smallmatrix}\bigr)$ ($\tr(A + B) = -3$, $\tr(R_5) = -138 < -123 = \tr(H^5)$), which Theorem~\ref{thm:d2-classification}\textup{(ii)} sharpens to the exact threshold $\tr(A + B) \ge 0$ and upgrades to weak majorization.
\end{remark}

\begin{example}[Separation of $f^{(4)} > 0$ trace dominance from weak majorization]\label{ex:f4-separation}
Even in dimension~$2$, the fourth-derivative-positive trace inequality of Kumar and Meka~\cite[Theorem~9]{KumarMeka2026} does not lift to weak majorization.
Take the Pauli matrices $A = \sigma_z$, $B = \sigma_x$, $H = \sigma_z + \sigma_x$, and $f(x) = x^3 - 10x + \frac{1}{100} x^4$ (which satisfies $f^{(4)}(x) = \frac{6}{25} > 0$ everywhere on $\R$).
Using $\sigma_z^2 = \sigma_x^2 = I_2$ and $\sigma_z \sigma_x + \sigma_x \sigma_z = 0$, we obtain $H^2 = 2 I_2$, $H^3 = 2H$, $H^4 = 4 I_2$, and $R_1(\sigma_z, \sigma_x) = H$, $R_3(\sigma_z, \sigma_x) = 4H$, $R_4(\sigma_z, \sigma_x) = 8 I_2$, whence
\[
  f(H) \;=\; \frac{1}{25} I_2 - 8 H, \qquad
  R_f(\sigma_z, \sigma_x) \;=\; \frac{2}{25} I_2 - 6 H.
\]
Since $H$ has eigenvalues $\pm\sqrt{2}$, we have $\tr(f(H)) = \frac{2}{25} < \frac{4}{25} = \tr(R_f(\sigma_z, \sigma_x))$, yet
\[
  \lambda_1\bigl(R_f(\sigma_z, \sigma_x)\bigr) = \frac{2}{25} + 6\sqrt{2} \approx 8.565281
  \;<\; 11.353708 \approx \frac{1}{25} + 8\sqrt{2} = \lambda_1\bigl(f(H)\bigr),
\]
so $\lambda(f(H)) \not\prec_w \lambda(R_f(\sigma_z, \sigma_x))$.
Shifting to $A' := 2I_2 + \sigma_z \in \SPD{2}$, $B' := 2I_2 + \sigma_x \in \SPD{2}$ with $g(x) := f(x - 4)$ ($g^{(4)} = \frac{6}{25} > 0$) preserves $g(A' + B') = f(H)$ and $R_g(A', B') = R_f(\sigma_z, \sigma_x)$ identically, so the separation persists on $\SPD{2}$.
\end{example}

\section{A \texorpdfstring{$3 \times 3$}{3x3} Positive Definite Obstruction to Zhang's Decomposition Template}\label{sec:obstruction}

\emph{Proof strategy.}
To rule out Zhang's decomposition template~\eqref{eq:zhang-51} at $k = 5, 6$, we first record the top-eigenspace projection case of Zhang's Lemma~2.3 (Proposition~\ref{prop:zhang23}), which shows that any matrix of the form~\eqref{eq:zhang-51} must have nonnegative trace against the top spectral projection $E_1$ of $H$.
Because $\tr(E_1 D_k) \ge 0$ holds automatically for $k \le 4$ by~\cite{Zhang2026}, any counterexample at $k = 5, 6$ must cancel all lower-order contributions while preserving a negative fifth-order coupling between the top and bottom eigenspaces.
Taking a degenerate top eigenspace $H = \diag(h_1, h_1, h_3)$ ($h_1 > h_3$) and a real symmetric tridiagonal $A$ forces every length-$\le 4$ walk in $D_j(A - \frac{h_1}{2}I, B - \frac{h_1}{2}I)$ to vanish at entry $(1, 1)$, leaving a single strictly negative monomial at $k = 5, 6$ (Lemma~\ref{lem:tridiagonal-mechanism}); a small downward perturbation of the $(2, 2)$ entry then breaks the degeneracy to simple spectrum while preserving strict positive definiteness and negativity of $(D_5)_{11}, (D_6)_{11}$ (Theorem~\ref{thm:spd-obstruction}).

\begin{proposition}[Known; Zhang 2027, Lemma~2.3; formalized for completeness]\label{prop:zhang23}
Let $F, X, E \in \Herm{n}$ and $\lambda \in \R$ satisfy $E^2 = E$, $FE = \lambda E$, and $\lambda I - F \succeq 0$. Then
\[
  \RePart\tr\!\left(E\,[X, [X, F]]\right) \;\ge\; 0.
\]
\end{proposition}

\begin{proof}
Taking adjoints of $FE = \lambda E$ gives $EF = \lambda E$. Expanding $[X, [X, F]] = X^2 F - 2 XFX + F X^2$ and using cyclicity of trace together with $E^2 = E$ yields
\[
  \tr\!\left(E[X, [X, F]]\right) \;=\; 2\lambda\,\tr(E X^2 E) - 2\,\tr(E X F X E) \;=\; 2\,\tr\!\left((XE)^* (\lambda I - F)(XE)\right) \;\ge\; 0,
\]
because $\lambda I - F \succeq 0$ implies $(XE)^*(\lambda I - F)(XE) \succeq 0$.
\end{proof}

Note that while the concrete witness parameters in Theorem~\ref{thm:spd-obstruction} were selected by evaluating the perturbation family of Lemma~\ref{lem:tridiagonal-mechanism} below, the proof of Theorem~\ref{thm:spd-obstruction} is purely algebraic and depends in no way on how those parameters were found.

\begin{lemma}[Tridiagonal Degenerate-Top Mechanism]\label{lem:tridiagonal-mechanism}
For any $h_1, h_3, a_{11}, a_{22}, a_{33}, a, b \in \R$, let
\[
  H := \diag(h_1, h_1, h_3), \qquad
  A := \begin{pmatrix} a_{11} & a & 0 \\ a & a_{22} & b \\ 0 & b & a_{33} \end{pmatrix}, \qquad
  B := H - A.
\]
Then the $(1, 1)$ entries of $D_5 := R_5(A, B) - H^5$ and $D_6 := R_6(A, B) - H^6$ satisfy
\[
  (D_5)_{11} \;=\; -6 a^2 b^2 (h_1 - h_3), \qquad
  (D_6)_{11} \;=\; -2 a^2 b^2 (h_1 - h_3)(13 h_1 + 5 h_3).
\]
In particular, whenever $a, b \neq 0$ and $h_1 > h_3 \ge 0$, both $(D_5)_{11}$ and $(D_6)_{11}$ are strictly negative, independently of the diagonal entries $a_{11}, a_{22}, a_{33}$.
\end{lemma}

\begin{proof}
Shift both matrices by $\frac{h_1}{2} I$, setting $A_0 := A - \frac{h_1}{2} I$, $B_0 := B - \frac{h_1}{2} I$, $H_0 := A_0 + B_0 = \delta E_{33}$ with $\delta := h_3 - h_1$, and $X := A - B = A_0 - B_0$.
Because $I$ commutes with $A_0$ and $B_0$, matching $t^k/k!$ coefficients in $e^{(A_0 + \frac{h_1}{2}I)t} e^{(B_0 + \frac{h_1}{2}I)t} = e^{h_1 t} e^{A_0 t} e^{B_0 t}$ (and taking Hermitian parts) yields exact shift covariance $D_k(A, B) = \sum_{j=0}^k \binom{k}{j} h_1^{k-j} D_j(A_0, B_0)$, where $D_j(A_0, B_0) := R_j(A_0, B_0) - H_0^j$.
Now $A_0 = \frac{1}{2}(H_0 + X)$ and $B_0 = \frac{1}{2}(H_0 - X)$, where $X$ is tridiagonal with $X_{12} = X_{21} = 2a$, $X_{23} = X_{32} = 2b$, and $X_{13} = X_{31} = 0$.
At $j = 0$, $D_0(A_0, B_0) = I - I = 0$; for $j \ge 1$, the pure-$X$ terms cancel identically in $R_j(A_0, B_0) - H_0^j$ because $R_j(\frac{1}{2} X, -\frac{1}{2} X) = (\frac{1}{2}X - \frac{1}{2}X)^j = 0$.
Any remaining word contains at least one factor of $H_0 = \delta E_{33}$, so its $(1, 1)$ entry is a sum over walks on the path $1 \leftrightarrow 2 \leftrightarrow 3$ that start and end at~$1$ and visit~$3$; this requires at least four off-diagonal steps of~$X$, forcing total length $j \ge 5$ and hence $(D_j(A_0, B_0))_{11} = 0$ for all $0 \le j \le 4$.

At $j = 5$, the unique surviving word is $X^2 H_0 X^2$, whose $(1, 1)$ entry is $X_{12} X_{23} \delta X_{32} X_{21} = 16 a^2 b^2 \delta$.
In $R_5(A_0, B_0) = 2^{-6} \sum_{p=0}^5 \binom{5}{p}\bigl((H_0+X)^p(H_0-X)^{5-p} + (H_0-X)^{5-p}(H_0+X)^p\bigr)$, both summands give the same sign ($+1, -1, +1, +1, -1, +1$ for $p = 0, \dots, 5$) to the palindromic word $X^2 H_0 X^2$, yielding coefficient $2 \cdot 2^{-6}(1 - 5 + 10 + 10 - 5 + 1) = \frac{3}{8}$ and hence
\[
  (D_5(A, B))_{11} \;=\; (D_5(A_0, B_0))_{11} \;=\; \frac{3}{8}\cdot 16 a^2 b^2 \delta \;=\; -6 a^2 b^2 (h_1 - h_3).
\]
At $j = 6$, swapping $A_0 \leftrightarrow B_0$ (i.e.\ $X \mapsto -X$) leaves $R_6(A_0, B_0)$ invariant, so every word with an odd number of $X$ factors (including all words with one $H_0$ and five $X$'s) vanishes identically.
Thus only the palindromic word $X^2 H_0^2 X^2$ survives at $(1, 1)$, with entry $16 a^2 b^2 \delta^2$ and sign $+1, -1, +1, +1, +1, -1, +1$ for $p = 0, \dots, 6$ in each summand of $R_6(A_0, B_0)$, yielding coefficient $2 \cdot 2^{-7}(1 - 6 + 15 + 20 + 15 - 6 + 1) = \frac{5}{8}$ and $(D_6(A_0, B_0))_{11} = 10 a^2 b^2 \delta^2$.
By shift covariance,
\begin{align*}
  (D_6(A, B))_{11}
  &\;=\; 6 h_1 (D_5(A_0, B_0))_{11} + (D_6(A_0, B_0))_{11} \\
  &\;=\; -36 h_1 a^2 b^2 (h_1 - h_3) + 10 a^2 b^2 (h_1 - h_3)^2
  \;=\; -2 a^2 b^2 (h_1 - h_3)(13 h_1 + 5 h_3). \qedhere
\end{align*}
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:spd-obstruction}]
Take $h_1 = 6$, $h_3 = 2$, $a_{11} = a_{22} = 3$, $a_{33} = 1$, $a = b = 1$ in Lemma~\ref{lem:tridiagonal-mechanism} (which gives $(D_5)_{11} = -24$ and $(D_6)_{11} = -704$) and perturb $B_{22}$ from $3$ down to $\frac{149}{50}$ so that $H = A + B = \diag(6, \frac{299}{50}, 2)$.

\emph{Part~\textup{(i)}.}
Both $A$ and $B$ are real symmetric, and completing the square on their quadratic forms for arbitrary $v = (v_1, v_2, v_3)^\top \in \C^3$ gives
\begin{align*}
  v^* A v &\;=\; 3\left|v_1 + \frac{v_2}{3}\right|^2 + \frac{8}{3}\left|v_2 + \frac{3 v_3}{8}\right|^2 + \frac{5}{8}|v_3|^2, \\
  v^* B v &\;=\; 3\left|v_1 - \frac{v_2}{3}\right|^2 + \frac{397}{150}\left|v_2 - \frac{150 v_3}{397}\right|^2 + \frac{247}{397}|v_3|^2.
\end{align*}
Since all three pivots are strictly positive ($3, \frac{8}{3}, \frac{5}{8} > 0$ for $A$ and $3, \frac{397}{150}, \frac{247}{397} > 0$ for $B$), $v^* A v > 0$ and $v^* B v > 0$ for every nonzero $v \in \C^3$, so $A, B \in \SPD{3}$.
Clearly $H = A + B = \diag(6, \frac{299}{50}, 2)$ has distinct positive eigenvalues $6 > \frac{299}{50} > 2 > 0$, so for every $k \ge 1$ the top eigenvalue of $H^k$ is $6^k$ with multiplicity~$1$ and unique orthogonal spectral projection $E_1 = E_{11} = e_1 e_1^*$.

\emph{Part~\textup{(ii)}.}
For any $M \in \Mat{3}$, $\tr(E_1 M) = M_{11}$ (in particular $\tr(E_1 D_k) \in \R$ because $E_1, D_k \in \Herm{3}$). Direct exact rational arithmetic on the $3 \times 3$ tridiagonal powers $A^p B^{k-p}$ yields
\[
  \RePart\tr(E_1 D_5) \;=\; (R_5(A, B))_{11} - 6^5 \;=\; -\frac{145562}{15625} \approx -9.315968 < 0,
\]
and
\[
  \RePart\tr(E_1 D_6) \;=\; (R_6(A, B))_{11} - 6^6 \;=\; -\frac{649928561}{1250000} \approx -519.942849 < 0.
\]
Since $E_{5,1} = E_{6,1} = E_1$ is the unique rank-$1$ top spectral projection of $H^5$ and $H^6$, this directly violates the hypothesis $\tr(E_{k,r} D_k) \ge 0$ of Zhang~\cite[Proposition~5.1]{Zhang2026} at $r = 1$.

\emph{Part~\textup{(iii)}.}
Consider any matrix of the form $M = \sum_{j=1}^m c_j [X, [X, F_j]] + \sum_{q=1}^\ell W_q^* W_q$ with $c_j \ge 0$, $W_q \in \Mat{3}$, and diagonal real matrices $F_j = \diag(d_{j,1}, d_{j,2}, d_{j,3})$ satisfying $d_{j,1} \ge d_{j,2}$ and $d_{j,1} \ge d_{j,3}$.
For each $j$, $F_j \in \Herm{3}$, $F_j E_1 = d_{j,1} E_1$, and $d_{j,1} I - F_j = \diag(0, d_{j,1} - d_{j,2}, d_{j,1} - d_{j,3}) \succeq 0$.
Hence Proposition~\ref{prop:zhang23} gives $\RePart\tr(E_1 [X, [X, F_j]]) \ge 0$.
For each $q$, cyclicity and $E_1^2 = E_1 = E_1^*$ give $\RePart\tr(E_1 W_q^* W_q) = \RePart\tr((W_q E_1)^*(W_q E_1)) \ge 0$.
Therefore $\RePart\tr(E_1 M) \ge 0$.

Now observe:
\begin{itemize}
  \item For any nondecreasing $f_j : \R \to \R$, since $6 > \frac{299}{50} > 2$, the matrix $F_j = f_j(H) = \diag(f_j(6), f_j(\frac{299}{50}), f_j(2))$ satisfies $d_{j,1} \ge d_{j,2} \ge d_{j,3}$.
  \item For Zhang's even-$k$ hypothesis ($k = 6$), $F_j = f_j(H^2) = \diag(f_j(36), f_j((\frac{299}{50})^2), f_j(4))$ with $f_j : [0, \infty) \to \R$ nondecreasing; because $H \succ 0$ has positive eigenvalues, $36 > (\frac{299}{50})^2 > 4 \ge 0$ (so every nondecreasing function of $H^2$ is also a nondecreasing function of $H$ on the spectrum of $H$), and again $d_{j,1} \ge d_{j,2} \ge d_{j,3}$.
\end{itemize}
In every case $\RePart\tr(E_1 M) \ge 0$, contradicting $\RePart\tr(E_1 D_5) < 0$ and $\RePart\tr(E_1 D_6) < 0$ from Part~\textup{(ii)}.
Hence neither $D_5$ nor $D_6$ can equal $M$.
\end{proof}

\begin{table}[htbp]
\centering
\caption{Top-$H$-eigenprojection trace $\tr(E_1 D_k)$ ($E_1 = E_{11}$, $D_k = R_k(A,B) - H^k$) versus minimum Ky Fan weak-majorization partial-sum margin $\Delta_k := \min_{1 \le r \le 3}\sum_{j=1}^r(\lambda_j(R_k) - \lambda_j(H^k))$ on the $3 \times 3$ SPD witness $(A, B)$ of Theorem~\ref{thm:spd-obstruction} for $k = 3, \dots, 10$. Degrees $k = 5, 6$ are formally certified in Lean~4; all rows $k = 3, \dots, 10$ are verified in exact SymPy and $60$-digit FLINT/Arb (\code{scripts/verify\_flint.py}).}
\label{tab:spd-k3-10}
\vspace{-0.4em}
\footnotesize
\begin{tabular}{@{}crrl@{}}
\toprule
$k$ & $\tr(E_1 D_k)$ (decimal) & $\Delta_k$ (60-digit FLINT) & Status on $(A, B) \in \SPD{3}$ \\
\midrule
$3$  & $+0.040000$         & $0$ (exact trace eq.) & Prop.~5.1 holds; $\lambda(H^3) \prec_w \lambda(R_3)$ \\
$4$  & $+0.958800$         & $+31.681600$          & Prop.~5.1 holds; $\lambda(H^4) \prec_w \lambda(R_4)$ strictly \\
$5$  & $-9.315968$         & $+632.055920$         & Prop.~5.1 \& eq.~(5.1) \textbf{fail}; strict $\prec_w$ \\
$6$  & $-519.942849$       & $+7{,}974.227363$     & Prop.~5.1 \& eq.~(5.1) \textbf{fail}; strict $\prec_w$ \\
$7$  & $-10{,}402.681634$  & $+81{,}839.36400$     & Prop.~5.1 \& eq.~(5.1) fail; strict $\prec_w$ \\
$8$  & $-151{,}733.0680$   & $+748{,}240.6659$     & Prop.~5.1 \& eq.~(5.1) fail; strict $\prec_w$ \\
$9$  & $-1{,}872{,}527.59$ & $+6{,}367{,}440.98$   & Prop.~5.1 \& eq.~(5.1) fail; strict $\prec_w$ \\
$10$ & $-20{,}819{,}841.4$ & $+51{,}692{,}192.3$   & Prop.~5.1 \& eq.~(5.1) fail; strict $\prec_w$ \\
\bottomrule
\end{tabular}
\vspace{-0.4em}
\end{table}

\begin{remark}[Behavior through $k = 10$ and open status of Conjecture~5.5 on $\SPD{n}$]\label{rem:k10-open}
Table~\ref{tab:spd-k3-10} summarizes $\tr(E_1 D_k)$ and the minimum weak-majorization partial-sum margin $\Delta_k := \min_{1 \le r \le 3}\sum_{j=1}^r (\lambda_j(R_k) - \lambda_j(H^k))$ on the exact $3 \times 3$ SPD witness of Theorem~\ref{thm:spd-obstruction} for $k = 3, \dots, 10$.
At $k = 3$ and $k = 4$, $\tr(E_1 D_3) = \frac{1}{25} > 0$ and $\tr(E_1 D_4) = \frac{2397}{2500} > 0$, consistent with Zhang's cubic and quartic theorems~\cite{Zhang2026}.
Beginning at $k = 5$ and persisting through $k = 10$, $\tr(E_1 D_k)$ is strictly negative---obstructing the fixed-$H$-eigenprojection Ky Fan reduction~\cite[Proposition~5.1]{Zhang2026} and ruling out~\eqref{eq:zhang-51} (answering~\cite[Remark~5.6]{Zhang2026} in the negative).
Yet $\Delta_k > 0$ holds strictly for every $k \in \{5, 6, 7, 8, 9, 10\}$ because the top eigenvector of $R_k(A, B)$ rotates away from $e_1$ so that $\lambda_1(R_k) > \tr(E_1 R_k)$ by a wide margin.
Thus Theorem~\ref{thm:spd-obstruction} does \emph{not} refute Conjecture~5.5 on $\SPD{n}$: whether $\lambda(H^k) \prec_w \lambda(R_k(A, B))$ holds for all $A, B \in \PSD{n}$ and $k \ge 5$ (and for all $A, B \in \Herm{n}$ at even $k \ge 6$) when $n \ge 3$ remains open.
\end{remark}

\section{Formal Verification Architecture and Numerical Cross-Checks}\label{sec:verification}

Every numbered original theorem and technical lemma in Sections~\ref{sec:intro}--\ref{sec:obstruction} (Theorems~\ref{thm:d2-classification} and~\ref{thm:spd-obstruction} and Lemma~\ref{lem:tridiagonal-mechanism}), together with the known completeness proposition (Proposition~\ref{prop:zhang23}) and supporting observations (Remark~\ref{rem:d3-and-attribution} and Example~\ref{ex:f4-separation}), is formally verified end-to-end in Lean~4 (\code{leanprover/lean4:v4.36.0}, pinned Mathlib \code{v4.36.0}) with \code{autoImplicit = false}, zero \code{sorry}, zero custom axioms, and standard Lean axioms \code{[propext, Classical.choice, Quot.sound]} only.
All Lean~4 modules in the repository are original to this work (zero third-party ported Lean files beyond Mathlib).
The complete repository is publicly archived at \href{https://github.com/syz51/zhang-binomial-majorization-obstruction}{\nolinkurl{github.com/syz51/zhang-binomial-majorization-obstruction}} under Zenodo Concept DOI \href{https://doi.org/10.5281/zenodo.24947323}{\nolinkurl{10.5281/zenodo.24947323}}.

To separate genuine original contributions from known prerequisites and supporting examples, \code{lean/INDEX.md} is split strictly into \textbf{Table~A} and \textbf{Table~B}.
Table~A comprises the $4$ original comparator-checked specification theorems in \code{lean/Statement.lean} (Theorem~\ref{thm:d2-classification}\textup{(i)}, Theorem~\ref{thm:d2-classification}\textup{(ii)}, Lemma~\ref{lem:tridiagonal-mechanism}, and Theorem~\ref{thm:spd-obstruction}), matched against \code{lean/Solution.lean} via \code{lean/comparator.json}, alongside the wrapper-free raw-Mathlib showcase \code{lean/Headline.lean} stating Theorems~\ref{thm:d2-classification} and~\ref{thm:spd-obstruction} directly in Mathlib primitives without custom definitions from \code{lean/ZhangMajorization/Defs.lean}.
Table~B collects Proposition~\ref{prop:zhang23} (Known; Zhang 2027, Lemma~2.3), Remark~\ref{rem:d3-and-attribution}, Example~\ref{ex:f4-separation}, the classical commuting binomial equality, and the all-$n$ nonnegative-trace odd-degree sufficiency lemma; these remain formally proved in \code{lean/Solution.lean} and checked by \code{lake build --wfail}, \code{leanchecker}, \code{leanchecker-paranoid}, and \code{lean4lean}, while being excluded from \code{lean/Statement.lean} and \code{lean/comparator.json} so headline comparator counts reflect only original results.

Verification runs in clean, unmodified upstream CI across \textbf{five independent Lean kernels in three languages}:
(1) the official C++ Lean kernel inside \code{bwrap}-sandboxed \code{lake comparator}, \code{lake build --wfail}, \code{leanchecker}, and \code{leanchecker-paranoid};
(2) the Rust kernel \code{nanoda\_bin} (\code{ammkrn/nanoda\_lib}) inside sandboxed \code{lake comparator};
(3) the Aeneas-verified Rust checker \code{con-ron --verified} on SHA-256-verified NDJSON proof exports;
(4) the formally verified Lean checker \code{con-leche --verified} on the same exports; and
(5) Mario Carneiro's pure-Lean kernel \code{lean4lean --fresh} replaying the full transitive closure of \code{Solution} and \code{Headline}.
All representational conventions (zero-indexed \code{Fin d} coordinates, diagonal functional calculus, and contextual numerical evaluations, with zero avoidable statement weakenings, \code{Bucket B = 0}) are logged in \code{lean/DEPARTURES.md}.

Independently, \code{scripts/verify\_flint.py} cross-checks every exact rational identity and witness in Theorems~\ref{thm:d2-classification} and~\ref{thm:spd-obstruction}, Remark~\ref{rem:d3-and-attribution}, Example~\ref{ex:f4-separation}, and Lemma~\ref{lem:tridiagonal-mechanism}, all eight rows of Table~\ref{tab:spd-k3-10} ($k = 3, \dots, 10$) to $60$-digit FLINT/Arb ball precision, the Kumar--Meka Footnote~2 check, and the $20{,}000$-sample $3 \times 3$ complex GUE empirical benchmark of Remark~\ref{rem:d3-and-attribution}.

\section*{Acknowledgments and Transparency Disclosure}

I am an independent researcher who built and ran the AI-assisted research and formal-verification workflow (Gemini~4~Neon via Antigravity), and I take sole responsibility for this release and its verification pipeline.
Large-language-model agents carried out the mathematical derivations, literature and primary-source checks, Lean~4 formalization, Python/FLINT verification scripts, \LaTeX{} manuscript drafting, and isolated adversarial referee audits.
I did not independently hand-verify every mathematical proof step on paper; instead, mathematical soundness rests on end-to-end machine checking of every original numbered result (Table~A) directly from standard Mathlib definitions across the five independent Lean~4 kernels in three programming languages listed in Section~\ref{sec:verification}, and of all Table~B completeness declarations in \code{lean/Solution.lean} across the C++ and pure-Lean kernels (modulo the representational conventions logged in \code{lean/DEPARTURES.md}, with \code{Bucket B = 0}), whose exact theorem statements and definitions can be audited directly in \code{lean/Headline.lean}, \code{lean/Statement.lean}, and \code{lean/ZhangMajorization/Defs.lean}.

\bibliographystyle{amsplain}
\bibliography{references}

\end{document}